\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{lmodern,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{23,57,79}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfdisplaydoctitle=true]{hyperref}
\usepackage{longtable,booktabs,array,calc,graphicx}
\usepackage[T1]{fontenc}
\usepackage{fancyvrb}

\newsavebox{\formula}
\newcommand{\fitmath}[1]{\sbox{\formula}{$\displaystyle #1$}\ifdim\wd\formula>\linewidth\resizebox{\linewidth}{!}{\usebox{\formula}}\else\usebox{\formula}\fi}
\hypersetup{pdftitle={The minimum product of Hadwiger numbers}}
\newcommand{\secx}[1]{\subsection{\texorpdfstring{\color{ink}#1}{#1}}}
\pdftrailerid{}
\hypersetup{pdfauthor={},pdfsubject={Mathematics preprint, version 2}}
\begin{document}
\thispagestyle{plain}
{\small\scshape\color{ink} Research preprint\enspace\textbar\enspace v2\par}
\vspace{2mm}
{\LARGE\bfseries\color{ink} The minimum product of Hadwiger numbers\par}
\vspace{1mm}
\hrule
\vspace{4mm}

\textbf{Abstract.} We prove that the product of the Hadwiger numbers of graphs covering the edges of the complete graph on $n$ vertices is at least $n$. For edge partitions with $n\ge2$, equality requires either a single nonempty part or two complementary paths on four vertices, up to empty parts. Both results have Lean proofs.

Write $h(G)$ for the largest order of a complete minor of a finite simple graph $G$. A model of such a minor is a family of pairwise disjoint, nonempty connected vertex sets with at least one edge between each pair. We prove Conjecture 1.7 of Hogben, Lin and Young \cite{HLY}.

\textbf{Theorem.} Suppose $G_1,\ldots,G_r$ are graphs on the same set of $n\ge1$ vertices, and every pair of distinct vertices is adjacent in at least one graph. Then
\[
                 \prod_{i=1}^r h(G_i)\ \ge\ n.
\]
In particular, for every $r\ge2$ the minimum product over edge decompositions of $K_n$ is $n$. Take one complete graph and $r-1$ edgeless graphs for equality.

In the notation of \cite[Theorem 5.4]{HLY}, the previously established bounds are
\[
             (0.513)^{r-2}n\le\eta^\times(r;n)\le n.
\]
Here the minimum is over all partitions, including empty parts. For the variant requiring every part to contain an edge, our classification in Section~6 shows that the minimum, when defined, is strictly greater than \(n\) for \(r\ge3\).

The proof uses the following dichotomy. If the two largest minor orders are comparable, adding upper bounds on the numbers of edges suffices. Otherwise the complement of a graph with largest minor order is sparse enough to construct a larger minor by repeated removal of small dominating stars.

\secx{1. Two graphs}
Kostochka \cite{K} proved the lower bound \(\lceil(3n-5)/2\rceil\) for a graph and its complement when both have edges, as reported in \cite[Remark 5.3]{HLY}. We prove the bound $n$ for two covering graphs by the argument used in our formal proof. Call the graphs red and blue, with Hadwiger numbers $a,b$. In a counterexample of smallest order, deleting a vertex shows $n-1\le ab$, hence $n=ab+1$. Both numbers are at least two. There is no connected red dominating set of size at most $b$. Deleting one would lower the red minor order by at least one, since the set can be added as a branch to any model in the remainder. Minimality would give $n\le b+(a-1)b$. The symmetric statement holds in blue.

At any vertex $v$, assign each other vertex to one of its incident colors at $v$. If the red class has at most $(a-1)(b-1)$ vertices, divide it into at most $a-1$ blocks of size at most $b-1$. Each block with $v$ is a red star. Since it does not dominate, some vertex is blue-adjacent to all its vertices. These witnesses together with $v$ form a blue dominating star of size at most $a$, impossible. Thus both classes have size at least $(a-1)(b-1)+1$. If $a,b\ge3$, their sum exceeds $ab$. If $a=2$, the red graph is a forest. A vertex of red degree at most one violates the same lower bound. The case $b=2$ follows by symmetry.

\newpage
\secx{2. Removing small colors}
We will use the fact that a graph of Hadwiger number at most three has a vertex of degree at most two whenever it is nonempty. Here is a proof.

Suppose a connected graph has minimum degree at least three. Take an inclusion-maximal connected nonempty vertex set $A$ whose complement contains a nonempty induced subgraph $U$ of minimum degree at least two. A singleton works initially. Pick a vertex $x$ outside $A$ with a neighbor in $A$. Then $T=V\setminus(A\cup\{x\})$ induces a forest, since otherwise a cycle would allow us to enlarge $A$ by $x$. The set $T$ is nonempty because $U$ has at least three vertices.

Every vertex $y$ of degree at most one in $T$ has a neighbor in $A$ by the original degree bound. It must lie in $U$, since otherwise $A\cup\{y\}$ works with the same $U$. Its two neighbors in $U$ must therefore include $x$ and a vertex of $T$. Thus $T$ has no isolated vertices. Take a path between two leaves in one of its components. Each leaf is adjacent to $x$ and has a neighbor in $A$. Splitting the path at one edge gives two connected branch sets that, with $A$ and $\{x\}$, form a $K_4$ minor. Applying this argument in a component proves the fact.

Consequently, if $1\le h(G)\le3$, there is an independent set of size at least $n/h(G)$. For $h=1$ the graph is edgeless and for $h=2$ it is a forest. In each case one can repeatedly choose a vertex of current degree at most $h-1$ and remove its closed neighborhood.

Now induct on the number of colors. For one color the graph is complete, and the two-color case was proved above. If $h(G_i)\le3$, restrict all other colors to such an independent set in $G_i$ and apply induction. The minor orders cannot increase under restriction, so the theorem follows. We may assume $r\ge3$ and that every minor order is at least four.

\secx{3. A dense graph lemma}
Suppose the average degree of the complement of $G$ is less than $D$, and positive integers $d,\ell$ satisfy $d<2^\ell$ and
\[
            2d\bigl(3d+(H+1)(\ell+1)\bigr)+nD\le2dn.             \tag{1}
\]
Then $h(G)>H$. In the complement, delete vertices of current degree greater than $d$ until none remain. Each deletion removes more than $d$ remaining edges. Since the initial number is less than $nD/2$, the remaining order is greater than $3d+(H+1)(\ell+1)$.

\newpage
On the remaining vertices return to $G$ and choose a center $x$. At most $d$ other vertices are nonneighbors of $x$. While more than $3d+1$ vertices remain, $x$ has at least $2d$ neighbors. Let $U$ be the set of vertices still undominated by the star centered at $x$. Each vertex of $U$ misses at most $d$ neighbors of $x$, hence is adjacent to at least half of them. Counting edges from $U$ to the neighbors of $x$ shows that some neighbor is adjacent to at least $|U|/2$ vertices of $U$. As long as $U$ is nonempty this is a new leaf, since the leaves already chosen have no neighbor in $U$. Add it to the star. After $\ell$ repetitions at most $d/2^\ell<1$ vertices remain undominated. This yields a connected dominating set of order at most $\ell+1$. Delete it and repeat. The size bound permits $H+1$ rounds. Before the last round more than $3d+\ell+1$ vertices remain. The deleted sets form the desired model, since each dominated all later sets when chosen.

\secx{4. Density estimates}
We use a consequence of the complete-minor bounds of Wood \cite{W}. Write $F(h)=h^2$ for $h\ge50$ and $F(h)=2c_h$ for $3\le h\le49$, with the following consecutive entries.
\[
\begin{array}{c|l}
 h&c_h\\ \hline
3\text{--}9&2,4,6,12,19,30,38\\
10\text{--}19&48,56,66,75,85,95,103,114,123,133\\
20\text{--}29&145,153,164,174,186,195,206,217,228,238\\
30\text{--}39&248,259,270,280,290,299,312,321,332,342\\
40\text{--}49&353,364,374,384,395,401,412,423,432,442
\end{array}
\]
For $h=h(G)\ge3$ the bound is
\[
                         2e(G)/n < F(h)\le h^2.                       \tag{2}
\]
For the table, the small-order certificates of \cite{W} give a $K_{h+1}$ minor at density $e(G)/n\ge c_h$. The formal verification uses the integer thresholds directly. It checks the predicates in the six files \texttt{S004} through \texttt{S044} at increments of eight and applies the soundness argument with the density hypothesis $e(G)/n\ge c_h$.

For $h\ge50$ Wood's Theorem~1 gives average degree less than $9(h+1)\sqrt{\log(h+1)}<h^2$. The latter comparison holds at $50$ and the ratio to $h^2$ decreases thereafter by logarithmic differentiation. The Lean proof also gives a direct route to the weaker quadratic estimate. In Wood's two reductions take $c=h^2/2$ and $R=\lfloor h^2/6\rfloor$. The logarithm in the second reduction is at most $19/10$. In the core lemma take $m=h-1$, all $k_i=\lfloor h/11\rfloor$ and $L_i=k_i+1+\lfloor k_i/2\rfloor$. The certificate checks these inequalities for the entire range and lifts the resulting minor twice.

\newpage
\secx{5. The product bound}
Order the Hadwiger numbers decreasingly. Denote the first two by $H,a$, and the product of the rest by $b$. Then $H\ge a\ge4$ and $b\ge4$. We show strict inequality for this case. Suppose $n\ge Hab$. In the complement of the first graph the average degree is less than
\[
 D=F(a)+\begin{cases}F(b)& b<16,\\ ab& b\ge16.\end{cases}
 \qquad D\le a(a+b).
\]
Indeed, the other colors cover that complement. For $b<16$ there is just one factor and $b\le a$. Otherwise the sum of the squares of the remaining orders is at most $a$ times their sum, which is at most $ab$ because the factors are at least four.

If $F(H)+D<Hab$, adding the two average degree bounds gives $n-1<F(H)+D\le Hab-1$ by integrality, impossible. This handles $H\le3a$, since
\[
                         H^2+a^2+ab< Hab .
\]
To check it, the difference of the two sides is convex in $H$ and negative at $a$ and $3a$ for $a,b\ge4$.

If $H>3a$ and $s=a+b\ge20$, take $d=as$ and $\ell=\lfloor s/2\rfloor$. Then $d\le(2\ell+1)^2<2^\ell$, by induction from $\ell=10$. Also
\[
 2\bigl(3d+(H+1)(\ell+1)\bigr)
 \le 3Hs+2H+s+2\le H(4s-16)\le Hab.
\]
Here $H(s-18)\ge s+2$ and $(a-4)(b-4)\ge0$. Since $D\le d$, (1) holds. This contradicts the definition of $H$.

For clarity, the following is the entire remaining finite check. Loop over $4\le b\le a$, $a+b<20$ and $3a<K\le50$. Put $q=Kab$, $D=F(a)+F(b)$, $d=D$ except that $d=31$ when $D=16$, and $\ell=1+\lfloor\log_2d\rfloor$. In every case one of the following holds:
\[
 \begin{aligned}
 &K<50\quad\text{and}\quad F(K)+D< q,\\
 &D\le 2d\quad\text{and}\quad
  2d\bigl(3d+(K+1)(\ell+1)\bigr)\le q(2d-D).
 \end{aligned}
\]
For this range $b<16$ and $b\le a$ follow from $a+b<20$, since $a\ge4$ and there can be only one remaining factor. The calculation is reproduced by \texttt{check\_small} in \texttt{Estimates.lean}. Use $K=\min(H,50)$. The first case gives the degree contradiction. In the second, divide by $K$ and observe that the left side after division decreases with $K$. Thus the inequality holds with $H$ in place of $K$, and enlarging $Hab$ to $n$ gives (1). This proves the theorem. \hfill$\square$

\secx{6. When is the product minimal?}
For an exact edge partition with $n\ge2$, call a color active if it contains an edge. Equality holds precisely when one color is active, or when $n=4$ and the two active graphs are complementary paths on four vertices.

First take two active colors. Suppose $n=ab$ and induct on $n$. If $a,b\ge3$, a connected red dominating set of size at most $b$ would leave at least $(a-1)b$ vertices. On the remainder the product is at most $(a-1)b$ by the branch argument of Section~1. The bound just proved forces equality with orders $a-1,b$. Both colors are still active and one order is at least three, contradicting induction. The same applies in blue. The star argument of Section~1 now gives at least $(a-1)(b-1)+1$ vertices in each class, more than $ab-1$ in total.

Suppose next $a=2$ and $b\ge3$. Take a vertex $x$ of red degree at most one in the forest. Delete $x$ and its red neighbors. Every remaining vertex is blue-adjacent to $x$, so the minor orders are at most $2,b-1$. At least $2(b-1)$ vertices remain. Again equality is forced and both colors remain active. Induction gives $b-1=2$, so $n=6$. This is impossible. Red has at most five edges and blue at most nine, by repeatedly removing a vertex of degree at most two as in Section~2. In general the latter argument gives $2n-3$ edges for $n\ge2$.

Thus $a=b=2$ and $n=4$. Each forest must have three edges. Neither tree can be a star since its complement would contain a triangle. The two paths do give equality.

Finally induct on the number of active colors, ignoring edgeless ones. With at least three active colors, Section~5 excludes equality when all orders are at least four. For a color of order $t=2$ or $3$, restrict the others to an independent set of size at least $n/t$ as in Section~2. Their product is at most $n/t$. Equality must hold throughout, and no order drops, so every remaining color stays active. By induction there are precisely two others, both forests, and $n=4t$. At $n=8$ the three forests have at most $21$ edges in total. At $n=12$ the two forests and the remaining graph have at most $22+21$ edges. Neither suffices. A single active color always gives equality. \hfill$\square$

\subsection{Formal verification}
The theorem \texttt{Hadwiger.cover\_product} allows overlapping edge sets. For decompositions, \texttt{Hadwiger.minimum\_product} combines this bound with the extremal example. The equality classification is \texttt{Hadwiger.equality\_iff}. The \href{https://github.com/ishan-1729/clopen-problems/tree/f87f88f159b39b519095f2e40d66717efd442c8f/results/hadwiger-product/lean/full}{Lean development and replay script} accompany the proof. The script checks the pinned source of Wood's auxiliary lemmas and the adapted files before compiling them.

\end{document}